\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={Short sums of distinct divisors of primorials},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ph}{\operatorname{e}}
\newcommand{\PP}{\mathbb P}

\title{Short sums of distinct divisors of primorials}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $h(N)$ be the least $k$ such that every integer from $1$ to $N$ is a sum of
at most $k$ distinct positive divisors of $N$, with value $+\infty$ if no such
$k$ exists. I give an argument for $h(x\#)\asymp\log x\log\log x$, where $x\#$
is the product of the primes up to $x$. The matching lower order follows from
work of Campbell on practical numbers. For the upper bound I estimate sums of
reciprocals of squarefree products on successive scales. A weighted covering
lemma assigns shifts to these products. A common offset in the exposure of their
digits controls the loss in passing to differences. A Fourier estimate on paired
blocks then gives an interval of approximation. The original sums have only
positive terms.
\end{abstract}

\noindent\textbf{Keywords:} practical numbers, primorials, sums of distinct divisors, Egyptian fractions, additive bases.

\noindent\textbf{2020 Mathematics Subject Classification:} 11B13, 11A25, 11N25.

\section{Introduction}
Write $k_N(m)$ for the least number of distinct positive divisors of $N$ summing
to $m$, and put $k_N(m)=+\infty$ if there is no such sum. Thus $h(N)=\max_{1\le
m\le N} k_N(m)$, and $N$ is practical if and only if $h(N)<\infty$. I use
\[
 P=x\#=\prod_{p\le x}p,\qquad A=\log x,\qquad L=\log A.
\]
All estimates are for sufficiently large $x$. I use $\ph(z)=\exp(2\pi i z)$ and
$\widehat\mu(\xi)=\int\ph(\xi y)\,d\mu(y)$.
\begin{theorem}\label{main}
For sufficiently large $x$,
\[
                 h(x\#)\asymp AL .
\]
\end{theorem}
Put $\Lambda=\log\log N$. \citet[Theorem~1]{Campbell} obtained
$h(N)\ge\Lambda\log\Lambda/128$ for sufficiently large practical numbers.
Badalov improved the leading coefficient to one, and Kominers obtained a
positive second term; see \citet[Section~1 and Theorem~1]{lower} for these two
results. For primorials, \citet[Proposition~7]{K} obtained the upper bound
$O(\Lambda^2)$. In Section~10, \citet{lower} asks whether
$h(N)\ll\Lambda^{2-\delta}$ for some fixed $\delta>0$ along an infinite sequence
of practical numbers. Since $\log\log P=A+o(1)$ by the prime number theorem,
\cref{main} gives such a saving on the primorials themselves. It does not
determine the leading constant.

I recall a short proof of the required lower bound. Put $D(v)=\#\{q\mid P:q\le
e^v\}$.
For $\sqrt x\le v\le x/e$, Rankin's bound with $s=\log(x/v)/A$ gives
$\log D(v)\le G(v)=(v/A)(\log(x/v)+O(1))$: indeed
$\sum_{p\le x}p^{-s}\ll x^{1-s}/A$ uniformly for $0\le s\le1/2$ by dyadic
summation. Take a fixed positive upper constant in $G$. Starting at $v_0=\sqrt
x$ and adding $\log D(v_i)$ each step requires at least $\int_{\sqrt
x}^{x/e}dv/G(v)=AL-O(A)$ steps to reach $x/e$.
For any smaller number $k$ of terms, order them decreasingly and take the
maximal prefix of length $i$ passing the thresholds $Pe^{-v_j}$ in positions
$j+1$, $0\le j<i$. By complementary divisors there are at most $e^{v_i-v_0}$
prefixes; the remaining sum lies between $0$ and $kPe^{-v_i}$. Summing the
prefix count times $1+kPe^{-v_i}$ over $i\le k$ gives at most
$(k+1)^2Pe^{-v_0}=o(P)$ targets. This is the threshold argument of
\citet{lower}.

For the final remainder I use the following estimate of
\citet[Proposition~7]{K}. For every positive integer $R\le P$,
\begin{equation}\label{tail}
 k_P(R)\ll A\left(L+\log\left(2+\frac{x}{1+\log(P/R)}\right)\right).
\end{equation}
Replacing $x$ by its integer part here does not affect the estimate. The
essential task is to approximate by sums of $1/q$, $q\mid P$, down to relative
scale $\exp(-x\exp(-C_0 L))$.

The distinction between two Fourier estimates is important. A bound for the sum
of the suprema on separated frequency cells will be used repeatedly, from large
frequencies to small ones. A pointwise saving will be used only once per band.
The two estimates need not come from the same sum. In particular I do not have
to produce a local interval for each stage.

Here is the obstruction addressed in the proof. A reciprocal product has many
digits of choice in total, but these choices need not be evenly distributed.
Translating a sparse set of positions to cover nearly all positions by random
shifts alone generally costs an extra logarithm. Instead I use two or three
factors. Differencing in all but the first factor adds their positions. I do
this for a whole vector of summands, with a different first split allowed in
every coordinate. The joint restriction of the paths in \cref{saturation} need
not preserve independence; the argument in \cref{box} is designed for precisely
that situation.

\section{Covering with two kinds of translates}
All convolutions in this section use normalized counting measure on a finite
abelian group $G$. A list may have repetitions.
\begin{lemma}\label{cover}
For $0\le f\le1$, $p=\E f>0$, there are lists $B_2,B_3$ of total length $O(1/p)$
such that at every $u$
\[
 \sum_{a\in B_2}\frac{(f*f)(u-a)}p+
 \sum_{a\in B_3}\frac{(f*f*f)(u-a)}{p^2}\ge c
\]
for an absolute $c>0$.
\end{lemma}
\begin{proof}
Put $g=f*f$. Choose $b>0$ a weighted median of $g$ with weight $g/p^2$. Thus
both $\{g\le b\}$ and $\{g\ge b\}$ have at least half the weight. Write
$K=p/b\ge1$. For $\lceil C/p\rceil$ independent uniform shifts $a$, the sum of
$g(v-a)\one_{g(v-a)\le b}$ has mean at least $Cp/2$ and individual bound $b$.
The exponential lower-tail bound (apply $e^{-z}\le1-(1-e^{-1})z$ on $[0,1]$)
gives a choice $B_3$ for which
\[
 U=\{v:\textstyle\sum_{a\in B_3} g(v-a)<p\},
 \qquad |U|/|G|=\delta\le e^{-c_1 CK}.
\]
Take $C$ large. If the contribution from $B_3$ in the lemma is less than $1/10$,
then $u-s\in U$ with probability at least $0.9$ when $s$ has density $f/p$. For
two independent samples $s,s'$ at least half the probability lies on $g(s+s')\ge
b$. Removing pairs with $u-s\notin U$ loses at most $1/10$. Thus for some $z_u$
with $g(z_u)\ge b$ the function
\[
 V_u(y)=\one_U(y) f(u-y)f(z_u-u+y)
\]
has integral at least $b/4$: average the retained fraction conditional on the
heavy sums. While a point $u$ fails both the third-sum threshold and the
threshold $1/10$ for the second sum, append $u-z_u$ to $B_2$. For a later choice
$v$,
\[
 \E_y V_u(y)V_v(y)\le \E_y f(z_u-u+y)f(v-y)=g(v-u+z_u).
\]
Since $\E V_u^2\le p$, after $m$ choices the integral of the square of the sum
of these functions is at most $mp+2mp/10$, but by Cauchy it is at least
$(mb/4)^2/\delta$ if $\delta>0$. Hence $m\ll\delta K^2/p\ll1/p$. If $\delta=0$
no correction is needed.
\end{proof}

\section{A block estimate}
Here and below digit steps start at index zero. A tree of step $h_0$ uses
intervals of mesh $e^{-jh_0}$, $j=0,1,\ldots$, with $e^{h_0}$ an integer. A
regular probability tree uses uniform children and the same number of children
at each node on a level. Its profile is the log of this number divided by $h_0$.
Endpoints can be assigned consistently. A vector of independent paths may also
be used: when the prefix has depth $v$ in logarithmic units, its scalar output
$W$ lies within $B e^{-v}$ of a chosen centre, where $B\ge1$ and $\log B=O(A)$.
The centre is a function only of that prefix. No separation of the first tree's
centres is imposed. For the other tree use scalar $Y\in[0,1]$ with ordinary
interval centres. Write $Q(r)$ for the largest probability of an interval of
length $r$.

\begin{lemma}\label{matrix}
Let $0<\epsilon<1$, $H=m h_0$, $m,n$ positive integers with $m\le n$, $h_0\gg
A^2$, and $e^{-O(h_0)}\le|\lambda|e^{-nh_0}\le 1/B$. Pair steps of $W$ from the
left with steps of $Y$ from the right through $n$ steps. Partition the $n$ steps
into nonempty blocks of at most $m$ steps, and select any subset of the blocks
of exactly $m$ steps. For a selected block starting at $j$ in $W$, the $Y$ block
starts at $n-j-m$. Assume that on each contributing prefix at $j$ the
conditional $Q_W(e^{-(j+m)h_0})$ is at most $e^{-H+\epsilon H}$. Noncontributing
prefixes may be excluded by a weight vanishing on all their leaves. Suppose the
corresponding regular $Y$ block has log branching $b_j H$. Then, with arbitrary
separate weights of modulus at most one on the leaves,
\[
 \left|\E f(W)g(Y)\ph(\lambda WY)\right|
 \le \exp\left(-\tfrac12\sum_{\rm selected} b_j H+
 O\left(\#\text{blocks}\cdot(h_0+\epsilon H)\right)\right).
\]
Here weights may depend on the paths, and $b_j H$ refers to the original
unweighted log branching. The two path measures in this lemma are independent.
The bound also holds when one tree ends early, by continuing with deterministic
refinements of actual points.
\end{lemma}
\begin{proof}
\emph{The local norm.}
Use $I,J$ for the parents in a matched pair of blocks of log length $D$ and
$I',J'$ for their respective children at the ends of the blocks. If the parent
log depths are $v,w$, then $v+w+D=nh_0$. With centres $x_I,y_J$ put
\[
 a_{I'}=e^v(x_{I'}-x_I),\quad b_{J'}=e^w(y_{J'}-y_J),
 \quad\omega=\lambda e^{-v-w}.
\]
Thus $|a_{I'}|\le2B$, $|b_{J'}|\le 2$. With the conditional child probabilities
on both sides, the local map is
\[
 (T_{I,J}F)(J')=\sum_{I'}\PP(I'\mid I)\ph(\omega a_{I'} b_{J'})F(I').
\]
Its $L^2$ norm is at most one by Jensen's inequality. On a selected block, if
$I$ has a contributing path, I claim the stronger bound
\[
             \|T_{I,J}\|_{2\to2}\le \exp(-b_j H/2+O(h_0+\epsilon H)).
\]
Write $\mu,\sigma$ for the laws of $a_{I'},b_{J'}$. Enlarging a child-centre
interval to include the leaves and covering by intervals of the original length
gives
\[
 Q_\mu(e^{-H})\le (4B+4)e^{-H+\epsilon H},
 \qquad Q_\sigma(e^{-H})\le3e^{-b_jH}.
\]
The latter inequality uses the regular grid on the second side. For the former,
in the coordinates multiplied by $e^v$ each leaf differs from its child centre
by at most $Be^{-H}$.

Here is the analytic estimate used below as well. If $\mu$ is supported on
$[-2B,2B]$, $R_0\ge1$, and $G(t)=\int F(a)\ph(ta)\,d\mu(a)$, then
\[
 \int_{-R_0}^{R_0} (|G|^2+|G'|^2)\,dt
 \ll (1+B^2)R_0 Q_\mu(1/R_0)\|F\|_2^2 .
\]
Indeed majorize the interval by $e^\pi e^{-\pi t^2/R_0^2}$. Fourier
transformation gives the kernel $R_0 e^{-\pi R_0^2(a-a')^2}$, whose integral in
either variable is $\ll R_0Q_\mu(1/R_0)$ by splitting into intervals of length
$1/R_0$. Apply the same argument to $2\pi i aF$. If several children have
identical centres, first take the conditional mean of $F$ given its centre, a
contraction.

On each unit interval $U$, $\sup_U|G|^2\ll\int_U(|G|^2+|G'|^2)$. Each such
interval has probability at most $O(1+e^H/|\omega|)e^{-b_jH}$ under $\omega
b_{J'}$. Since $e^{H-O(h_0)}\le|\omega|\le e^H$ on a selected block, summing
with $R_0=4e^H$ proves the claim.

\emph{Passing from one pair of depths to the next.}
For prefix pairs $K,L$ with depths adding to $nh_0$ define
\[
 F_{K,L,r}=\E\left[f(W)\ph(\lambda W y_L)
       \left(\frac{W-x_K}{B e^{-v_K}}\right)^r\ \middle|\ K\right]\quad(r\ge0).
\]
Here $v_K$ is the log depth of $K$. At a fixed pair of depths use the norm
\[
 \mathcal N=\sup_{r\ge0}4^{-r}
 \left(\sum_{K,L}\PP(K)\PP(L)|F_{K,L,r}|^2\right)^{1/2}.
\]
The input for the block is indexed by $(I',J)$, the output by $(I,J')$. Set
$u_{I'}=a_{I'}/B$, $z_{I'}=e^{v+D}(W-x_{I'})/B$ and $\Delta=\lambda B
e^{-nh_0}$.
The normalized parent displacement is $u_{I'}+e^{-D}z_{I'}$. Moreover
\[
 \lambda W(y_{J'}-y_J)=\lambda x_I(y_{J'}-y_J)+
       \omega a_{I'}b_{J'}+\Delta z_{I'}b_{J'}.
\]
Consequently the exact recursion, apart from the first unit phase in this
identity, is
\begin{align*}
 \ph(-\lambda x_I(y_{J'}-y_J)) F_{I,J',r}
 ={}&\sum_{a=0}^r\binom ra e^{-Da}
 \sum_{q\ge0}\frac{(2\pi i\Delta)^q b_{J'}^q}{q!}\\
 &{}\cdot\left[T_{I,J}\big(
          u_{I'}^{\,r-a} F_{I',J,a+q}\big)\right](J').
\end{align*}
All Taylor series here converge absolutely. For each fixed $a,q$ apply the local
bound and sum the squared inequalities with weights $\PP(I)\PP(J)$. The input
has exactly the product weights $\PP(I')\PP(J)$ and the output has
$\PP(I)\PP(J')$. If $I$ has no contributing path, all its input packets vanish.
This uses the original conditional child probabilities, never the probabilities
conditioned on $f\ne0$.

Now take the triangle inequality over $a,q$. Since $|u_{I'}|,|b_{J'}|\le2$,
dividing by $4^r$ shows that the norm ratio is bounded by the local norm bound
times
\[
 \sup_{r\ge0}(2/4+e^{-D})^r \exp(16\pi|\Delta|)=O(1).
\]
Indeed the input moment is $a+q$, contributing $4^{a+q-r}$ after normalization.
Initially the $W$ depth is $nh_0$ and the $Y$ depth is zero, so $\mathcal
N\le1$. At the end, for the root $I$ of the first tree and a final leaf prefix
$J$ of the second, write
\[
 \ph(\lambda W(Y-y_J))=
 \ph(\lambda x_I(Y-y_J))\sum_{q\ge0}
   \frac{(2\pi i\Delta)^q}{q!}
   \left(\frac{W-x_I}{B}\right)^q
   \big(e^{nh_0}(Y-y_J)\big)^q.
\]
The terminal pairing with $g(Y)$ costs at most $e^{8\pi|\Delta|}\mathcal N$ by
Cauchy--Schwarz. This proves the claimed product estimate.
\end{proof}

\section{Parameters and trees}
Throughout the main construction set
\[
 x^{1/200}\le t\le 2x e^{-C_0 L},\qquad T=t/1000,\qquad
 d=\frac{\log(x/t)}{A},\qquad \epsilon=A^{-3}.
\]
I distinguish the bulk $dA\ge C_2 L^2$ from the end range $dA<C_2 L^2$. The cost
allowed at each stage is
\begin{equation}\label{cost}
 K(t)=\begin{cases}1/d&\text{in the bulk},\\ \sqrt L/d&\text{in the end range}.\end{cases}
\end{equation}
The constants $C_0,C_2$ are sufficiently large and absolute. The order of
choices is as follows. Require the total log loss in splitting the prime pool
below to be at most $dT/2000$ even when added over four pools. This gives fixed
constants in the mass bounds, independent of any further increases to $C_0$.
Choose $C_1$ in the scale selection and the small constants in the concentration
proof using these fixed bounds. Finally enlarge $C_0$ in the end range and $C_2$
in the bulk so that the short multiplier errors are absorbed. Restrict
throughout to sufficiently large $x$ after all these choices.
Polynomial errors below are in $A$, not $x$. Reserve disjoint fixed intervals of
primes in $(x/10,x)$ for the main tree, short multipliers, tags, and padding.
Each contains $\asymp x/A$ primes. A tag is a prescribed prime occurring in
exactly one denominator. Padding means multiplying by an initial product of
primes from the padding pool to reach a desired size from below within a factor
$x$.

In the main pool take products $q$ of $r=\lceil 2T/A\rceil$ distinct primes.
Condition on a most populous dyadic bin $K\le q<2K$ and put $X=K/q$. For
$s=\lfloor v/A\rfloor\le r$,
\begin{equation}\label{prime}
 Q_X(e^{-v})\ll (r+1)(1+e^{-v}x^s)\binom{M-r+s}{s}^{-1},
\end{equation}
where $M$ is the pool size. In an ordered sample fix the last $r-s$ primes
before conditioning. The remaining product is a distinct integer at most $x^s$,
restricted by the interval and bin to a range of length $O(e^{-v}x^s)$. There
are $O(r+1)$ bins. In particular at $v\sim T/100$ the log inverse concentration
is at least $dT/200$.

Take step $h_*=\lceil A^{10}\rceil\log 2$ and $R=\lceil A^{12}\rceil$. Use
scales $h_i=h_* R^{2i}$ for $0\le i\le \lceil C_1 L\rceil+1$ with $C_1$ a
sufficiently large absolute constant. Truncate $T/100$ down to a multiple $V$ of
the largest scale. All these scales are $e^{O_{C_1}(L^2)}=o(T A^{-100})$. Make a
regular tree down to $V$ at step $h_*$. Start with one representative per
occupied cell. From the bottom up keep the dyadic range of child counts
supporting most surviving leaves, and trim to the lower power of two. This costs
a factor $O(h_*+1)$ per depth since children already have equal descendant
counts. Trim further to give total log branching between $dT/1000$ and $dT/500$,
possible by deleting binary factors. All retained leaves represent actual
products.

\paragraph{Four disjoint copies.}
I need four trees on disjoint prime pools with a common lower branching profile.
The following detail prevents a square from entering the denominators. In the
retained family $\mathcal F$ choose a core $D$ maximizing
$A^{6|D|}\#\{F\in\mathcal F:D\subset F\}$. Remove the core from members
containing it, replacing $K$ by $K/\prod_{p\in D}p$ so that the points do not
change. This loses at most $6rL\ll dT/C_0$ in log size. The remaining family has
an $A^6$-spread uniform law by comparing $D$ with $D$ enlarged by a test set
disjoint from it: the chance of containing a given $j$-set is at most $A^{-6j}$.

For completeness sample $m_0=\lceil A^{20r}\rceil$ members independently. With
probability $1-o(1)$ the empirical law is $(A^6/2)$-spread: the Chernoff failure
bound for any nonempty test set of size $j\le r$ is at most $\exp(-c
m_0(2/A^6)^j)$ and there are at most $(M+1)^{r+1}$ tests. By the spread lemma of
\citet[Theorem~1.2]{spread}, an independent Bernoulli sample of density $1/4$ of
the primes contains a sampled member with probability at least $0.9-o(1)$, since
$\log r=O(A)$. If the quarter contains less than a fraction $1/(100m_0)$ of the
remaining family its conditional chance of hitting the sample is at most
$1/100$. Thus in a random four-colouring all four colours simultaneously retain
at least this fraction with positive probability. Regularize each subtree again;
each log size loss is $O(rL)+o(dT)=O(dT/C_0)+o(dT)$. Taking $C_0$ sufficiently
large, the levelwise minimum profile $w$ of the four trees thus satisfies
\[
 c dT\le \sum w_j h_*\le C dT
\]
since every level count is bounded by the initial one. Use the same letter $w$
for the step function on $[0,V)$, zero elsewhere. Grouping steps into larger
steps preserves the averaged lower bound at each such step. After choosing the
scale, in the two trees used for differencing keep alternate children (ordered
by position) of each grouped node, losing at most $\log 2$ per step. Thus two
paths first differing at step $z$ are separated by at least the mesh of step
$z+1$. The four variables will be called $X,C_1^*,C_2^*,U$.

\section{Choosing a weighted set of positions}\label{profile}
Use $h=h_i$, $H=Rh$, $B_0=RH=h_{i+1}$, $N=\lfloor T/h\rfloor$. Write $w_h$ for
the mean of $w$ in each cell of length $h$, also viewed as a sequence indexed
from zero. The same convention applies to $B_0$. Outside $[0,V)$ put all weights
zero. Convolution sums use $\Z/N\Z$. Forward windows, time indices and
differences in the paired-block estimates use ordinary integer indices with zero
extension.

\begin{lemma}\label{choice}
One can arrange one of the following.
\begin{enumerate}
\item[(i)] In the end range, with $h=h_*$, the cells of length $B_0$ of mean at
most $1/\sqrt L$ carry mass $\gg dT$.
\item[(ii)] There is a function $0\le f\le1$ supported on positions $30\epsilon
N\le j<V/h$, with $p=N^{-1}\sum f_j\gg 1/K(t)$. At every position $j$ in its
support $f_j\gg d$ and for $1\le r'\le R$,
\begin{equation}\label{forward}
 \sum_{i=j}^{j+r'-1}w_h(i)\ge r'f_j,\qquad
 \sum_{i=j}^{j+r'-1} f_i\le 2r'f_j.
\end{equation}
In the end range $h=h_*$ in this alternative also.
\end{enumerate}
\end{lemma}
\begin{proof}
First suppose $dA\ge C_2 L^2$. Let $D_w=\int w\asymp dT$. For $F(u)=u\log u$,
$F(0)=0$, the integral of $F(w_{h_i})$ decreases under averaging. Its total
possible decrease is at most $D_w\log(V/D_w)=O(LD_w)$ by Jensen. Hence for some
$i\le\lceil C_1 L\rceil$ the loss from $h$ to $B_0$ is at most $\delta D_w$,
where $\delta$ is an arbitrarily small absolute constant. It follows that
\[
                \int |w_h-w_{B_0}|\ll\sqrt\delta D_w.
\]
Indeed on a cell of mean $a>0$ the tangent loss at $u$ is $u\log(u/a)-u+a\ge
(u-a)^2/(2(u+a))$ by integration of $1/u$; apply Cauchy--Schwarz.

Ignore cells of mean $a<c_0d$ with $c_0$ small. In each remaining cell omit the
last $R$ starts, and omit any start where a forward window of at most $R$ steps
contained in the cell has mean of $|w_h-a|$ greater than $a/2$. The number of
the latter starts times $a$ is at most twice the sum of the deviations in that
cell: successively use a witnessing window at the first remaining bad start and
skip its length. Thus the retained starts, each weighted $a/2$, still carry $\gg
dT$ mass in log units. Give $f$ that value there and zero elsewhere. The windows
involved stay in the same cell, so \eqref{forward} follows.

In the end range, if (i) fails with a threshold of half the mass, consider the
cells of mean $a>1/\sqrt L$. Subtract $1/(2\sqrt L)$ from $w_h$ in each such
cell. The sum is at least $a/2$ times the number of steps. At least that many
starts have all subsequent partial sums to the cell end nonnegative: take the
running suffix minima of the prefix sums, whose positive increments are at most
one and occur only at such starts. Delete the last $R$ starts and give the
others satisfying this condition weight $1/(2\sqrt L)$. Thus $p\gg d/\sqrt L$
and \eqref{forward} holds; here $d\le C_2 L^2/A=o(1/\sqrt L)$. In either
construction deleting the first $30\epsilon N$ positions costs $O(\epsilon)$ in
density, negligible for the claimed bounds.
\end{proof}

In (ii) I refine the two trees $C_1^*,C_2^*$ as follows. Fix a sufficiently
small absolute $\kappa>0$, and put
\[
 Q=2^{\lfloor h A^{-3}/\log2\rfloor},\quad
 \ell=\log Q,\qquad m_j=\left\lfloor\frac{\kappa h f_j}{\ell}\right\rfloor,
 \qquad M=\sum_j m_j .
\]
At step $j$ keep $Q^{m_j}$ separated children at each node. For $f_j>0$ the log
number available after alternate-child selection is at least $hf_j-\log
2\ge\kappa hf_j$, by \eqref{forward} with $r'=1$ and $hf_j\to\infty$ uniformly
on the support. If $m_j=0$ just keep one. Index the children by strings of $m_j$
symbols from an alphabet of size $Q$. Under the uniform law the $M$ symbols in
order are independent, and
\begin{equation}\label{atoms}
 \ell M\asymp\kappa pT,\qquad
 \frac{m_j}{M}\asymp \frac{f_j}{Np}\quad(f_j>0).
\end{equation}
Indeed $f_j\gg d\gg L/A$ on its support. Two paths differing first at a symbol
of step $z$ differ as real numbers by between $e^{-(z+1)h}$ and $e^{-zh}$. From
this point $M$ denotes the string length, not the size of a prime pool. The
first inequality of \eqref{forward} will supply randomness in $X$, and the
second limits the range of possible normalized differences.

\section{Uniform conditional concentration}\label{saturation}
I give a version that allows a simultaneous choice of different lags for all the
summands. In (ii) use one family of the form
\begin{equation}\label{raw}
 Z=\sum_{i=1}^k a_i e^{-s_i h} M_i X_i\prod_{\nu=1}^r C_{i\nu},
 \qquad r=1\ \text{or}\ 2,\qquad 1\le a_i\le x^2 .
\end{equation}
The shifts are fixed nonnegative integers at most $(1-10\epsilon)N$, $k\ll
K(t)$, the $X_i$ are independent copies of $X$, and the independent $C_{i\nu}$
come from the symbol trees $C_1^*$ and, for the second factor, $C_2^*$. In (i)
use $r=0$ and no auxiliary variables. Write $D_0=H$ in (ii), $D_0=R B_0$ in (i).
The $M_i$ are normalized short products drawn independently from their separate
pool by the bin construction in \eqref{prime}, with $\lceil D_0/A\rceil$
factors. They will be fixed before using the sum. Joint path restrictions below
are made under the original independent law.

For fixed base paths and any subset $I$ of coordinates in (ii), choose alternate
paths $\widetilde C_{i\nu}$ different from the base ones for $i\in I$. Let
$z_{i\nu}$ be the step of first disagreement. Write
\[
 q_i=s_i+\sum_\nu z_{i\nu},\qquad
 \beta_i=\prod_\nu \big[e^{z_{i\nu}h}(C_{i\nu}-\widetilde C_{i\nu})\big],\qquad
 W=\sum_{i\in I}a_i e^{-q_i h}\beta_i M_i X_i .
\]
Here $e^{-2h}\le|\beta_i|\le1$. In (i) take all coordinates with $q_i=s_i,\
\beta_i=1$. At an output start $j$ reveal the first $(j-q_i)_+$ steps of each
$X_i$ involved, continuing the tree deterministically as needed. Its output
centre uses the left endpoints for revealed digits and zero for variables not
yet started. The distance bound of \cref{matrix} holds with $B=10(1+k)x^2$.

In (ii) call a coordinate eligible at $j$ when
\[
 f_{j-q_i}>0,\quad j\ge q_i,\qquad
 f_{j-q_i}\ge\max_\nu f_{z_{i\nu}} .
\]
Call a start saturated if the sum of $f_{j-q_i}$ on eligible coordinates is at
least $K_0$, a large absolute constant. In (i) the criterion instead is that for
each dyadic step length $u/h$ with $\epsilon D_0/100\le u\le D_0$,
\begin{equation}\label{window}
 \sum_{i:j\ge q_i}(\log b_i(j,u)-\eta d u)_+\ge40u,
\end{equation}
where $b_i(j,u)$ is the descendant count in the next $u$ log units of tree $X_i$
starting at $j-q_i$, and $\eta>0$ is small and fixed.

\begin{lemma}\label{satlemma}
The $M_i$ can be fixed and a set $\mathcal G$ of joint base paths of probability
at least $1/2$ retained such that along every retained base path, for every
choice above, and every saturated start $0\le j\le N$, the original conditional
$W$ law given the indicated $X$ prefixes satisfies
\[
                 Q_W(e^{-jh-D_0})\le e^{-D_0+\epsilon D_0}.
\]
Here all numerical coefficients, including the two sets of auxiliary paths, are
fixed in the conditional law. The conditioning does not impose $\mathcal G$. In
particular the joint path restriction, which can correlate all the coordinates,
need not have any conditional independence property.
\end{lemma}
\begin{proof}
For $\epsilon D_0/10\le v\le D_0$ the concentration of $M_i$ at $e^{-v}$ is at
most
\[
             \exp(-v+O(v\log D_0/A+A))
\]
by \eqref{prime}. For any prescribed small $\eta_1>0$ the error plus $O(h)$ is
at most $\eta_1 d v$ by taking the constants in the cutoff and the bulk
threshold sufficiently large: $\log D_0=O_{C_1}(L^2)$ in the bulk and $O(L)$
otherwise, and $v/h\gg A^9$.

Fix base paths, the subset, the first disagreement steps and the start, but not
the alternate continuations. All statements in this proof concerning the short
multipliers use their product law independent of the base paths. For a
coordinate with $j\ge q_i$ let $\phi_i$ be the transform of its residual $X_i$
translated and rescaled into $[0,1]$ after the specified prefix. At $|\xi|=e^v$
choose a dyadic test $v/4\le u\le v$. Then the residual has concentration at
$e^{-v}$ at most $3/b_i(j,u)$. For any fixed $\beta$ of absolute value in
$[e^{-2h},1]$,
\begin{equation}\label{short}
 \E_{M_i}\sup_{|\beta'-\beta|\le e^{-v}/(10x^2)}
 |\phi_i(a_i M_i\beta'\xi)|^2
 \le \frac{\exp(2\eta_1 d v)}{b_i(j,u)}.
\end{equation}
Indeed a unit interval for $a_i M_i\beta\xi$ costs at most $O(e^{2h})$ times the
preceding concentration bound, and moving to $\beta'$ enlarges it by a bounded
amount. Sum the unit suprema up to $O(x^2 e^v)$ by the Gaussian and derivative
argument in \cref{matrix}; losses $e^{O(A+h)}$ are absorbed by the choice of
constants.

It is essential that one cannot simply exchange the supremum over continuations
with the averaging over $M_i$. I bound the number of short intervals in
\eqref{short} required to cover the continuations. In (ii), for an eligible
coordinate put $a=f_{j-q_i}$. For a single factor with first split $z$,
specifying the alternative down to step $z+\lceil (v+4A)/h\rceil+2$ restricts
the normalized difference to diameter at most $e^{-v-4A}$. The log number of
possibilities is at most
\[
                 2\kappa f_z(v+4A+4h)\le 3\kappa av
\]
when the window has at most $R$ steps, by \eqref{forward}. If it exceeds $R$,
the first $R$ steps cost at most $2\kappa f_z H$ and the remaining at most
$O(h)$, which is $o(av)$; in this case $v=H-O(h)$. Both normalized differences
have modulus at most one. Truncate each continuation as above and choose one
actual product for each pair of truncations. This uses at most $\exp(8\kappa
av)$ representatives, all independent of the short multipliers, and the product
error is at most $2e^{-v-4A}\le e^{-v}/(10x^2)$. A tree ending before the
truncation contributes just its actual leaf at that prefix. Also $\log
b_i(j,u)\ge au$. Summing \eqref{short} over the representatives bounds the
expectation of the supremum by
\[
 \exp\big(8\kappa av+2\eta_1dv-au\big)\le e^{-av/8}.
\]
It suffices to take $8\kappa\le1/16$ and $2\eta_1 d\le a/16$, possible by the
uniform lower bound on $a/d$. In (i) use \eqref{short} with $\beta=1$ and
$2\eta_1 v\le\eta u$.

For each fixed vector of alternate paths the conditional law of the $X_i$ given
their respective prefixes is still a product. In the transform of $e^{jh}W$ the
rescaling of the residual cancels $e^{(j-q_i)h}$. Taking a supremum of the
product is bounded by taking a product of the coordinate suprema, and only then
do I average over the independent $M_i$. For coordinates which are not eligible
I take the trivial bound one. In (ii) this gives $e^{-K_0v/8}\le e^{-8v}$ for
the expected squared supremum at a saturated start. In (i) use the minimum of
one and \eqref{short} in each active coordinate; the exponent saved is at least
$40u\ge10v$ by \eqref{window}.

For fixed base paths and fixed discrete data $I,(z_{i\nu}),j$, let $\Psi(\xi)$
be the supremum of the moduli of these conditional transforms over the alternate
continuations. The sets are finite. The nets used above may depend on $v$, but
the supremum is over the actual continuations at each frequency. By
Cauchy--Schwarz and integration,
\[
 \E_M\int_{-e^{D_0}}^{e^{D_0}}\Psi(\xi)\,d\xi
 \ll e^{\epsilon D_0/10}+\int_{\epsilon D_0/10}^{D_0} e^{-4v}e^v\,dv .
\]
For a law $\mu$, majorization by a translate of a scaled squared sinc gives
$Q_\mu(1/F)\ll F^{-1}\int_{-F}^F|\widehat\mu(\xi)|\,d\xi$: use $(\sin(\pi
Fx)/(\pi Fx))^2$, bounded below on $|x|\le1/(2F)$. Thus the failure probability
for any continuation is $O(e^{-\epsilon D_0/2})$ by Markov's inequality.

There are at most $2^k(N+1)^{2k+1}$ choices of the discrete data. Their log
number is $O((1+k)A)=o(\epsilon D_0)$ since $\epsilon D_0\gg A^{19}$ and
$k=O(A^2)$. For every fixed base path the probability of any failure over the
short multipliers is therefore $o(1)$ uniformly. Averaging this statement over
the base paths gives one fixed multiplier vector with bad path mass $o(1)$. Take
$\mathcal G$ to be the complement of that bad set. No union bound over all base
paths is being asserted.
\end{proof}

In (i) choose $k=\lceil C\sqrt L/d\rceil$ shifts independently and uniformly
from $0$ to $\lfloor(1-10\epsilon)N\rfloor$. For a start in $[T/20,T-20\epsilon
T]$ in log units, and a tested $u$, count only complete low-mean $B_0$-cells in
its source window per active coordinate. Their total $w$ mass divided by $u$ is
at most $1/\sqrt L$ and has expectation $\gg d$. Indeed each such cell beyond
the first $D_0$ has at least $(u-B_0)/h$ possible starts, $B_0=o(\epsilon D_0)$,
and the total lost mass is at most $D_0=o(dT)$. Subtracting $\eta d$ and taking
the positive part still leaves expectation $\gg d$. The same exponential
lower-tail bound as in \cref{cover} gives failure probability $\le e^{-cCL}$ per
length. There are $O(L)$ lengths, so one can fix shifts with at most $\epsilon
N$ failed starts. This choice precedes \cref{satlemma}.

\section{Parallel exposure of symbols}\label{box}
This section explains how I force many first disagreements without multiplying
the number of terms. Consider a complex function $F=F(X,C,D)$ of modulus at most
one, with arbitrary $X$ and independent arrays $C,D$ of $k$ strings of $M$
independent uniform symbols on $Q$ letters, all independent of $X$. I also allow
the one-array case $F(X,C)$. For each string fix a prefix length between $0$ and
$M$, collectively denoted by $a$. Draw primed copies independently conditional
on these prefixes, using the same $X$. Define
\[
 P(a)=\E F(X,C)\overline{F(X,C')}\quad\text{or}\quad
 P(a)=\E F(X,C,D)\overline{F(X,C',D)}
                   \overline{F(X,C,D')} F(X,C',D').
\]
In this section primes indicate the second paths in the coupling. The numbers
are nonnegative, at most one, nondecreasing in every prefix length, and at least
$|\E F|^4$. For example, with $D,D'$ fixed the second expression averages
squared moduli of conditional expectations of $F(X,C,D)\overline{F(X,C,D')}$
over $C$ given its prefixes and $X$. This gives monotonicity on the $C$ side and
symmetry gives the other side. With zero prefixes two uses of Cauchy--Schwarz
give the lower bound. No factorization of $F$ is required.

For every string independently pick an integer $r_i$ uniformly from
$-M,\ldots,M-1$, indexing both arrays this way. Independently pick one common
$s$ uniformly from $0,\ldots,M-1$. Let
\[
 a_i=[r_i+s]_0^M,\qquad a_i^+=[r_i+s+1]_0^M,
\]
where the brackets denote clipping to $[0,M]$. A string is active if $0\le
r_i+s<M$. Given $s$, each symbol index $0,\ldots,M-1$ occurs as the next active
index with probability $1/(2M)$, independently across strings. When $|\E F|\ge
e^{-\tau}$, telescoping for fixed $r_i$ gives
\begin{equation}\label{tel}
 \E_{s,r}\big(\log P(a^+)-\log P(a)\big)\le 4\tau/M.
\end{equation}

\begin{lemma}\label{off}
Assume $(1+Q^{-1/2})^{2k}\le3/2$ and $|\E F|\ge e^{-\tau}$. For any realization
of the offsets there is a subset $D_*$ of the active strings with
\[
 |D_*|\le 2\big(\log P(a^+)-\log P(a)\big)/\ell,\qquad \ell=\log Q,
\]
such that the following modified expectation has real part at least
$e^{-4\tau}/2$. Increase by one the prefix lengths on $D_*$, and inside the
expectation defining $P$ insert the indicator that in every other active string
the next two symbols (original and primed) differ.
\end{lemma}
\begin{proof}
Maximize $\log P(a+\one_D)-|D|\ell/2$ over subsets of the active strings.
Comparison with the empty set and monotonicity give the size bound. At the
maximizer $D_*$, put $a'=a+\one_{D_*}$. For any further subset $E$ of active
strings disjoint from $D_*$ one has $P(a'+\one_E)\le Q^{|E|/2}P(a')$. Write
$H_F$ for the integrand in the definition of $P$. Under the coupling at $a'$ let
$A_i$ be agreement of the next symbols in active string $i$ not in $D_*$. The
symbols are uniform given the common prefix. Thus $\PP_{a'}(\bigcap_{i\in
E}A_i)=Q^{-|E|}$ and the conditional law given these agreements is exactly the
coupling at $a'+\one_E$: each extra matched symbol remains uniform and the two
tails are still independently drawn. In particular one must not replace the
integral on the event of a collision by its probability alone. If $S$ denotes
the active strings outside $D_*$, the exact expression is
\[
 \E_{a'} H_F\prod_{i\in S}\one_{A_i^c}
 = \sum_{E\subseteq S}(-1)^{|E|}Q^{-|E|}P(a'+\one_E).
\]
The sum of the absolute values of the nonempty terms is at most
$((1+Q^{-1/2})^{2k}-1)P(a')$. The empty term is $P(a')\ge e^{-4\tau}$, and the
hypothesis bounds the total error by $P(a')/2$. This proves the lemma.
\end{proof}

\section{Frequency estimates for one stage}\label{frequency}
The following are separate requirements. All variables are in units of $e^{-t}$.
Put $a=T/5$.
\begin{proposition}\label{spec}
There exist sums $Z_1,Z_2$ each costing $O(K(t))$ terms such that
\begin{align}
 \sum_{\xi\in E}|\widehat\mu_{Z_1}(\xi)|&\le \exp(O(T/A^3)) \label{net}\\
 |\widehat\mu_{Z_2}(\xi)|&\le \exp(-c_3 dT)
 \quad(e^{T/3}\le|\xi|\le e^T).\label{single}
\end{align}
In \eqref{net}, $E$ is any $e^a$-separated subset of an interval of length
$e^T$, at any location. Every term after multiplication by $e^{-t}$ is a tagged
reciprocal between $e^{-t-T+5\epsilon T}$ and $x^2e^{-t}$.
\end{proposition}

For \eqref{net}, it suffices to show that on every regular subtree $Y$ obtained
by scaling and translating such a set into $[0,1]$, of log cardinality $b$, the
geometric mean of the moduli is at most
\begin{equation}\label{geom}
 \exp(-3b+O(\epsilon T)).
\end{equation}
Use regularization down to a depth just exceeding $T-a$ (one extra step
suffices), with deterministic prolongation afterwards. It loses
$O((T/h)\log(h+1))=o(\epsilon T)$ in log cardinality. Applying the assertion to
a superlevel set gives cardinality $\le\exp(O(\epsilon T))\lambda^{-1/3}$ at
threshold $\lambda$, which proves \eqref{net} by integration. A translation of
frequencies is harmless in the matrix estimate since it gives a weight on the
first variable.
For \eqref{single} use the fourth tree $Y=U$ in place of the frequency set,
multiplying the whole sum in each independent group by this variable, with a
fresh independent copy for each group. Take $b$ equal to its log branching
through $V$, so $b\gg dT$. For the pointwise argument one needs a bound on the
modulus of the average over $U$, not an average of moduli conditional on $U$;
the argument below also bounds the latter.

\paragraph{Paired starts.}
Let $m=D_0/h$. In \eqref{net} set $\Xi(y)=\xi_0+e^T y$ with arbitrary $\xi_0$,
$v=T$. In \eqref{single} put $\Xi(y)=\xi y$, $v=\log|\xi|$. In both cases set
$n_0=\lceil v/h\rceil+2$. Write $B_l$ for the log branching of $Y$ over the $m$
steps ending at $l$, divided by $D_0$, for $m\le l\le\lceil(T-T/5)/h\rceil+2$ in
the net case and $m\le l\le V/h$ in the other case; elsewhere set $B_l=0$. Thus
$0\le B_l\le1$ and $h\sum_l B_l=b+O(D_0)$ by counting each step in the
overlapping windows.

If $\mathcal J$ is any set of saturated output starts, define
\[
 \mathcal B(\mathcal J)=h\sum_{j\in\mathcal J}B_{n_0-j}.
\]
Choosing the best residue class of $j$ modulo $m$ gives disjoint paired blocks
of total log branching at least $\mathcal B(\mathcal J)$. The gaps can be filled
with $O(1+T/D_0)$ blocks, so \cref{matrix,satlemma} give
\begin{equation}\label{pack}
 \left|\E_{X,Y} \psi(X)\theta(Y)\ph(\Xi(Y) W)\right|
 \le\exp\{-\mathcal B(\mathcal J)/2+O(\epsilon T)\}
\end{equation}
for weights bounded by one, provided $\psi$ vanishes off the base good paths at
the fixed auxiliary values. Indeed $B e^{v-n_0h}\le1$ and $h/D_0\le1/R$. The
frequency translation gives a weight on $X$. In this use of \cref{matrix}, at a
prefix with no contributing path the input packet is zero. Otherwise the
concentration estimate holds for the whole original conditional law; the law
after restriction need not have this property. Variables omitted from $W$ may be
held fixed.

In (i) all but $\epsilon N$ starts in the tested region pass. The tested region
excludes paired mass only $O(\epsilon T+D_0)$, since $n_0-l$ is above $T/(20h)$
in both cases and each end index has weight at most one. Apply \eqref{pack} with
the good-path indicator and a phase $\theta(Y)$ taking the conditional transform
to its modulus. After dividing by the good probability the mean modulus is at
most $2\exp(-b/2+O(\epsilon T))$. Independent repetitions, with their own tags
and good laws, give the desired estimates by the arithmetic-geometric mean
inequality for \eqref{geom} and direct multiplication for \eqref{single}.

\subsection{The weighted construction in (ii)}
Apply \cref{cover} to $f$ from \cref{choice}. Use the shifts in $B_2$ in a
family \eqref{raw} with $r=1$ and those in $B_3$ in a separate family with
$r=2$, repeating each list a large fixed number $C_5$ of times \emph{within} the
family. Use representatives in $[0,N)$ and omit shifts above $(1-10\epsilon)N$.
For every tested $j=n_0-l$ with $B_l>0$, any difference of $j$ and two or three
supported positions belongs to $[0,(1-10\epsilon)N]$ as an ordinary integer:
$j\ge N/6$ for large $x$, $j\le N+3$, and each position lies between $30\epsilon
N$ and $N/100$. Thus there is no wraparound or loss from the omission. All these
choices precede the frequency test. In each family use the joint law conditioned
on $\mathcal G$ from \cref{satlemma}.

\paragraph{The random test.}
Use the experiment preceding \cref{off} for the strings of a family. Coordinate
$i$ is usable when all its $r$ strings are active. For each of these strings let
$z_{i\nu}$ denote the tree step containing its next symbol, and put
$q_i=s_i+\sum_\nu z_{i\nu}$. In advance of seeing any paths define
\[
 L_i(j)= f_{j-q_i}\one_{\{f_{j-q_i}\ge\max_\nu f_{z_{i\nu}}\}},
\]
with value zero when unusable or the source index is out of range. This is
precisely the contribution to saturation if first disagreements occur at the
specified symbols. For fixed common offset $s$ the different $i$ are
independent. For a shift $s_i$ the mean contribution at $j$ is at least an
absolute constant times
\[
 \frac{f^{*(r+1)}(j-s_i)}{p^r}.
\]
Indeed each active lag has unconditioned mass $m_z/(2M)\gg f_z/(Np)$ given $s$.
In the convolution sum at least a fraction $1/(r+1)$ of the weight has the first
factor at a position of maximum $f$ among the $r+1$ positions, by permutation
symmetry. This is why no selection of a single size class of $f$ is necessary.

For every tested $j$ the total mean over both lists is therefore $\gg C_5$.
Choose $C_5$ large enough that one family has probability at least $0.99$ of
contributing at least $2K_0$ at that index, by the exponential lower-tail bound
for independent variables in $[0,1]$. The family may depend on the index.
Summing with weights $h B_{n_0-j}$ shows that for at least one of the two
families the event
\begin{equation}\label{match}
 h\sum_{j:\sum_i L_i(j)\ge 2K_0} B_{n_0-j}\ge b/4
\end{equation}
has probability at least an absolute $c_4>0$, provided $b$ is larger than a
sufficiently large multiple of $\epsilon T$. Indeed the expected mass in that
family is at least $0.49(b-O(D_0))$, and the mass is at most $b+O(D_0)$. Fix
this family for the analysis of the given tree. Importantly, the estimate
depends only on the branching data of $Y$, not its individual paths.

\paragraph{From a large transform to off-diagonal terms.}
I claim that for this family
\begin{equation}\label{small}
 \E_Y \left|\E_{\mathcal G}\ph(\Xi(Y) Z)\right|
                  \le e^{-\gamma b}
\end{equation}
for an absolute $\gamma>0$ if $b\ge C_6\epsilon T$, with $C_6$ sufficiently
large. Here the inner expectation is conditional on the good event, and $Z$ is
the raw sum without any factor $U$. In particular the goodness test does not use
$Y$.

Suppose that \eqref{small} fails. Let $m(y)=\E_{\mathcal G}\ph(\Xi(y)Z)$ and set
$\theta(y)=\overline{m(y)}/|m(y)|$ when $m(y)\ne0$, and $1$ otherwise. On the
original independent path spaces use the single function
\[
          F=\theta(Y)\one_{\mathcal G}\ph(\Xi(Y)Z).
\]
Its mean is $\PP(\mathcal G)\E_Y|m(Y)|>e^{-\gamma b}/2$. Include both $Y$ and
the whole vector of $X_i$ in the common variable of \cref{box}. The one or two
symbol arrays are independent of this common variable. In either expression for
$P(a)$ the factors $\theta(Y)$ cancel identically. Thus all prefix decisions
below are made for the integrated moment, not separately at different values of
$Y$.

Take $\tau=2\gamma b$ (valid for large $x$) and note that
$(1+Q^{-1/2})^{2k}=1+o(1)$. For each realization of the offsets take a
maximizing set $D_*$ in \cref{off}, with a fixed rule for ties. By \eqref{tel}
and \eqref{atoms},
\[
          \E |D_*|\le \frac{8\tau}{\ell M}
                   \ll \frac{\gamma b}{\kappa pT}.
\]
Let $I$ consist of usable coordinates with no string in $D_*$. The functions
$L_i(j)$ for these coordinates are unchanged: the experiment has not shifted
their prefixes. Put $\mathcal J=\{j:\sum_{i\in I}L_i(j)\ge K_0\}$, restricting
to $0\le j\le N$. With $S_0$ denoting starts at threshold $2K_0$ before
discarding, one has the deterministic inequality
\[
 \begin{split}
 K_0 h\sum_{j\in S_0\setminus\mathcal J} B_{n_0-j}
 &\le \sum_{i\notin I} h\sum_{j=0}^N B_{n_0-j} L_i(j)\\
 &\le |D_*|\,h\sum_{j=0}^{N-1}f_j\le |D_*|\,pT .
 \end{split}
\]
Indeed unusable coordinates already have $L_i=0$. Each other omitted coordinate
costs a string, and the remaining summation uses ordinary, not cyclic,
translates of the zero-extended $f$.

Choose $\gamma$ sufficiently small after $\kappa,K_0,c_4$. By Markov the
probability of losing more than $b/8$ in paired mass is at most $c_4/2$. Since
\eqref{match} has probability at least $c_4$, fix one realization satisfying
\eqref{match} and losing at most $b/8$. No independence between these events is
used. It gives $\mathcal B(\mathcal J)\ge b/8$. The prefix coupling, the subset
$D_*$ and the imposed disagreements are all fixed for the full law of $Y$. By
\cref{off} the modified integral has real part at least
\[
                          \tfrac12 e^{-4\tau}=\tfrac12 e^{-8\gamma b}.
\]

\paragraph{Upper bound for the same integral.}
Fix all auxiliary paths and their primed copies under the modified coupling.
Ignore choices failing the disagreement indicators, which contribute zero. The
phase in the one-array expression uses the coefficient $C_i-\widetilde C_i$. For
two arrays the four phases combine, by the identity
\[
          cd-c'd-cd'+c'd'=(c-c')(d-d'),
\]
to give the product of the differences. For every surviving usable coordinate
these differences have the prescribed first splits, so the resulting sum on
these coordinates is exactly $W$ from \cref{saturation}. Hold the other $X_i$
fixed. Their phases become a weight on $Y$. The product of good-path indicators
is a weight on the remaining $X$ paths which vanishes unless the base path is
good. More explicitly, after fixing the unused $X_i$ the integrand in the
two-array case has the form
\[
 \underbrace{\prod_{a,b'\in\{0,1\}}\one_{\mathcal G}
      (X,C^{(a)},D^{(b')})}_{\text{function of }X_I}
 \ \underbrace{\ph(\Xi(Y)W_{\rm rest})}_{\text{function of }Y}
 \ \ph(\Xi(Y)W),
\]
where superscripts denote original or primed paths and $W_{\rm rest}$ is the
fixed sum on the omitted coordinates. In the one-array case there are just two
indicators. The remaining integrations have the product measure of $X_I$ and
$Y$, since the coupling concerns the symbol arrays only. The first weight is
bounded by the base indicator. It need not split as a product over $i$.
Consequently \eqref{pack} bounds the entire integral in modulus by
\[
                  \exp(-b/16+O(\epsilon T)).
\]
The bound is uniform in the fixed values and remains valid after integrating
them back. Taking also $8\gamma<1/64$ and then $C_6$ sufficiently large makes
this strictly smaller than $\tfrac12e^{-8\gamma b}$. This proves \eqref{small}.

\paragraph{Completing the frequency estimates.}
In each repetition take independent copies of both families. For the net sum the
geometric mean of the product of their moduli is bounded by the arithmetic mean
for the selected family; for the pointwise sum give each family a fresh
independent $U$ multiplying its entire sum and use \eqref{small} to bound its
unconditional modulus. A fixed number of repetitions proves \eqref{geom} and
\eqref{single}, with trivial bounds when $b<C_6\epsilon T$ in the net argument.
The number of terms is $O(1/p)=O(K(t))$. The fixed repetitions may have
different prescribed coefficients. Only their profiles and lists are required to
be the same.

\paragraph{Order of choices and actual terms.}
The trees and lists are chosen first. For every term prescribe a different tag,
including across stages, and choose the padding and hence the scalar. Only then
fix short multipliers and path restrictions for each family. Neither the symbol
couplings nor the discarded coordinates occur in the law of the actual sums.
They are used exclusively to estimate its transform.
Each term has a single shift $\sigma h$, and at most four normalized main
factors and one short multiplier. With tag $p_i$ and bin normalizations of
product $K_i$, pad just below $e^{t+\sigma h}/(p_i K_i)$. This is possible since
$\log K_i\le 4(2T+A)+D_0+A$, $t=o(x)$ and the padding pool has log product $\gg
x$. The resulting fixed coefficient is in $[1,x]$, exactly as allowed in the
averaging step. All factors are in $[1/2,1]$. The bounded shift range gives the
claimed minimum, and the disjoint pools and tags give distinct squarefree
denominators. This proves \cref{spec}.

\section{Joining the scales}
Take $t_1=C_4 A$, $t_{j+1}=1.0004 t_j$, $T_j=t_j/1000$. Stop at the first
$t_k\ge t_*=x\exp(-C_0 L)$. Put
\[
 a_j=t_j+T_j/5,\quad b_j=t_j+T_j,\quad c_j=t_j+T_j/3.
\]
Thus $a_{j+1}<b_j$, $c_{j+1}<b_j$. For $t_j\ge x^{1/100}$ take both sums of
\cref{spec}, independently, scaled by $e^{-t_j}$. Also take the net sum from
$x^{1/200}$ up to $x^{1/100}$, excluding the right endpoint. The proof of the
proposition applies unchanged down to $x^{1/200}$, since
$e^{O(L^2)}=o(tA^{-100})$ still holds. This overlap ensures that a trivial
length bound at the bottom of the net iteration will be harmless.

For $t_j<x^{1/100}$ take the following early pointwise sum. With $r=\lceil
2T_j/A\rceil$ take two independent bin variables from disjoint fixed
subintervals of the main pool. At $T_j/3\le v\le T_j$, \eqref{prime} gives
$Q(e^{-v})\le e^{-0.95v}$ on both sides, since $\log(x/t_j)\ge0.99A$ and $C_4$
is sufficiently large. The local matrix estimate proved by Gaussian
majorization, or the same integral argument with these two laws, bounds the
transform of their product at $e^v$ times a prescribed coefficient in $[1,x]$ by
$O(x^2 e^{-0.45v})$. Pad and tag as before without a shift. A sufficiently large
absolute constant number of copies gives modulus at most $e^{-4b_j}$ throughout
$[e^{c_j},e^{b_j}]$ in the actual frequency variable.

Let $\nu$ be the law of the sum of all stages. Write $F_j$ for the modulus of
the transform of the scaled net sum at a late stage. By \eqref{net}, on any
interval of length $e^{b_j}$, subdivision into pieces of length $e^{a_j}$ gives
\[
 \sum_{\rm pieces}\sup F_j\le 2\exp(O(T_j/A^3)).
\]
Indeed pick maxima on the closed pieces and use alternate pieces to obtain
separated samples. The same holds for a shorter interval. On a late band
$[e^{c_j},e^{b_j}]$, $t_j\ge x^{1/100}$, first take out the pointwise saving
$e^{-c_3 d_jT_j}$, where $d_j=\log(x/t_j)/A$. Then successively subdivide using
the net sums from $j$ down through the first net stage $j_0$ with $t_{j_0}\ge
x^{1/200}$. At each step the sum of products of the suprema increases by at most
the factor just estimated. On each final piece use the length bound
$e^{a_{j_0}}=\exp(O(x^{1/200}))$. Since $\sum_{i\le j}T_i\ll T_j$, this gives
\[
 \int_{e^{c_j}}^{e^{b_j}}|\widehat\nu(\xi)|\,d\xi
 \le \exp\{-c_3 d_j T_j+O(T_j/A^3+x^{1/200})\}
 \le e^{-c_3 d_j T_j/2}.
\]
The early bands are bounded directly by $e^{-3b_j}$. All unused transforms have
modulus at most one. Thus the integral on $e^{c_1}\le|\xi|\le e^{b_k}$ is
$o(1)$.

Take a fixed smooth probability density supported on $[-1,1]$ with transform
$O(\exp(-c\sqrt{|\xi|}))$, for instance the convolution of the uniform laws of
radii $6/(\pi^2 n^2)$ for $n\ge1$ (use the first $\gg\sqrt{|\xi|}$ sinc
factors). Smooth $\nu$ at radius $\rho=e^{-b_k+2\epsilon T_k}$. The integral
beyond $e^{b_k}$ is $o(1)$ by the decay. The support of $\nu$ is in
$[0,1/(10x)]$, since the total term count is polynomial in $A$ and each term is
at most $x^2e^{-t_1}$. The smoothed density has maximum at least one, attained
at some $z$. Its part below $e^{c_1}$ has derivative $O(e^{2c_1})$. Hence
throughout $[z-e^{-3c_1},z+e^{-3c_1}]$ the density is positive. Each such point
lies within $\rho$ of a sum. All terms exceed $3\rho$ by the minima in
\cref{spec} and the geometric spacing of the stages.

To finish, if $y=m/P\le e^{-t_*}$ apply \eqref{tail} at once. Otherwise take an
initial product $q_0$ of primes in $(x/20,x/10]$ just below or equal to $1/y$,
so $1/x\le q_0y\le1$. Greedily approximate $q_0y-z-2\rho$ from below by
reciprocals from $(x/20)\#$ to error at most $e^{-3c_1}/2$. Consecutive divisors
of a primorial have ratio at most two, by adjoining each new prime $p\le2M$ to
the previous product $M$ and merging the lists (Bertrand's postulate suffices).
The largest reciprocal not exceeding the current residual exceeds half that
residual unless it equals the residual. In fact the next larger reciprocal, if
needed, is strictly above the residual and at most twice the chosen one. Thus no
term repeats and $O(A)$ terms suffice. The available primorial is more than
large enough. Use the interval at $z$ for the remaining adjustment. The
unrepresented part of $q_0y$ is in $[\rho,3\rho]$ and below every summand.
Multiplication by $P/q_0$ gives distinct divisors and an integer remainder $R\le
Pe^{-t_*}$. Now $\log(P/R)\ge t_*=x e^{-C_0 L}$, so $\log(2+x/(1+\log(P/R)))\le
C_0L+O(1)$. Equation \eqref{tail} finishes with $O(AL)$ terms without
collisions.

Finally there are $O(A)$ early stages. Put $u_j=\log(x/t_j)$; it decreases in
constant steps to $C_0 L-O(1)$. The total cost of the net and late sums is
\[
 \ll \sum_{u_j\ge C_2 L^2}\frac{A}{u_j}
   +\sqrt L\sum_{C_0 L-O(1)\le u_j<C_2 L^2}\frac{A}{u_j}
 \ll A L + A\sqrt L\log L \ll A L .
\]
The end range is therefore allowed to cost more at each step. This completes the
proof of \cref{main}.

\section{A consequence for multiples}
\begin{corollary}
Fix $B\ge1$. Suppose $P=x\#$ divides $N$, $N\le P^B$, and every prime factor of
$N/P$ is at most $P+1$. Then, for sufficiently large $x$,
\[
 h(N)\asymp_B (\log\log N)\log\log\log N .
\]
\end{corollary}
\begin{proof}
Greedily group the prime factors of $N/P$, with multiplicity, into successive
products $q_1,\ldots,q_m\le P+1$, starting a new group when the next factor
would violate the bound. Consecutive groups have product greater than $P+1$, so
$m=O_B(1)$ by pairing disjoint neighbours. Put $D_i=\prod_{j\le i}q_j$, $D_0=1$.
Divide each target successively by $q_1,\ldots,q_m$. The digits multiplying
$D_{i-1}$ are less than $q_i$ and the final quotient multiplying $D_m$ is at
most $P$. Represent each by distinct divisors of $P$, using the empty sum for
zero. Scaling gives divisors of $N$; the terms at level $i$ lie in
$[D_{i-1},D_i)$, and the last ones in $[D_m,N]$. Thus $h(N)\le(m+1)h(P)$. The
reverse order follows from the general practical-number lower bound of
\citet[Theorem~1]{lower}.
\end{proof}

The argument determines order of magnitude only. In particular it leaves open
the size of the best leading constant on the primorials.

\end{document}